\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Gamma Conjecture II for even-dimensional intersections of two quadrics},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}

\newcommand{\RR}{\mathbb R}
\newcommand{\Db}{D^{\mathrm b}}
\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\ch}{\operatorname{ch}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\title{Gamma Conjecture II for even-dimensional\\intersections of two quadrics}
\author{Christopher D. Long}
\date{15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be a smooth complex intersection of two quadrics of dimension $2n$, with $n\geq 2$. We prove that Hu's predicted value $(-1)^n/2$ for the special primitive correlator implies Gamma Conjecture II for $X$. This gives the fourfold case using Hu's calculation. In higher dimensions the enumerative input is the subject of a companion paper. We deform the nonsemisimple factor of small quantum cohomology in a symmetric primitive direction. The Euler eigenvalues separate at orders $t^2$ and $t^{(2n+3)/2}$. Matching a Mellin integral to a modified Bessel equation determines a central asymptotic class, including its logarithmic constant. We identify the other classes by symmetry and realize the full basis by mutations in the derived category.
\end{abstract}

\section{The theorem and its enumerative hypothesis}

Let $X\subset\PP^{2n+2}$ be a smooth complex complete intersection of two quadrics, $n\ge2$. Write $H=c_1(\OO_X(1))$ and set
\[
 r=2n-1,\qquad m=2n+3=r+4,\qquad k=\lceil n/2\rceil .
\]
Thus $c_1(X)=rH$. Use the real primitive coordinates of Hu \cite[\S7.1, Lemmas 7.5--7.6]{Hu}, with a chosen maximal plane $\Pi$ and Poincar\'e pairing $(\, ,\, )_X$ satisfying
\begin{equation}\label{mark}
 [\Pi]=H^n/4+\tfrac12\sum_{i=1}^m\varepsilon_i,\qquad
 (\varepsilon_i,\varepsilon_j)_X=(-1)^n\delta_{ij}.
\end{equation}

\begin{theorem}\label{main}
Suppose that the genus-zero invariant of hyperplane degree $n$ satisfies
\begin{equation}\label{hyp}
 \langle\varepsilon_1,\ldots,\varepsilon_m\rangle^X_{0,m,n}=(-1)^n/2.
\end{equation}
Then $X$ satisfies Gamma Conjecture II of Galkin, Golyshev and Iritani \cite[Conjecture 4.6.1]{GGI}. More precisely, at a semisimple point of the big quantum product there is an admissible phase and a full exceptional collection $(E_1,\ldots,E_{4n+4})$ in $\Db(X)$ for which the asymptotic classes are $\widehat\Gamma_X\Ch(E_j)$, up to choices of signs.
\end{theorem}

\begin{corollary}\label{four}
Gamma Conjecture II holds for smooth intersections of two quadrics in $\PP^6$.
\end{corollary}
\begin{proof}
Hu proves \eqref{hyp} for $n=2$ in \cite[Theorem 1.6]{Hu}.
\end{proof}

Equation \eqref{hyp} is Hu's Conjecture 1.5. In higher dimensions the application of Theorem~\ref{main} depends on this input. A companion manuscript \cite[Theorem 1]{C} gives a proposed proof by degeneration and localization. For the distinction between \eqref{hyp} and the vanishing in another orthogonal basis, see Gubarevich \cite[Theorem 1.1 and Remark 1.2]{Gu}, who also announces work with D.~Zvonkine on this invariant. Only the numerical value in \eqref{hyp} is used here.

\subsection{Context and strategy}

Hu established convergence and generic tame semisimplicity for this family \cite[Corollary 5.4 and Theorem 6.1]{Hu}. Sanda and Shamoto proved a Dubrovin-type result for Fano complete intersections of index greater than one \cite[Theorems 1.2 and 7.9]{SS}. At the small point their description groups the solutions belonging to the zero eigenvalue into a single subspace. For the present family that subspace has dimension $m+2$. Our task is to determine its individual asymptotic classes after deformation and to realize them simultaneously by exceptional objects.

For a single smooth quadric hypersurface, see Hu and Ke \cite[Theorem 6.1]{QH}. The del Pezzo surface case of two quadrics is covered by Hu, Ke, Li and Su \cite[Theorem 1.4]{HK}. Here the small product retains a nonsemisimple factor along the divisor direction. We deform in the primitive directions instead. For a different connection problem involving Mellin and Bessel functions on a projective bundle over a quadric, see Li \cite{XL}.

We first identify the flags corresponding to the $r$ nonzero eigenvalues. Within the zero cluster, $m$ eigenvalues separate from a central pair on scale $t^2$, while the pair splits on scale $t^{m/2}$. A Gaussian integral determines the primitive part of the first central class. A second matching argument determines its remaining ambient parameter. We then prove integrality and construct a full exceptional collection using a root stack over $\PP^1$.

\subsection{Conventions}

Put the Novikov variable equal to one. Write $\star_\tau$ for the quantum product, $E$ for the Euler field and $\mu|_{H^{2j}}=j-n$. We often suppress $\tau$. Use the Gromov--Witten calibration $S$ and the framing
\begin{equation}\label{frame}
 s_v(\tau,z)=(2\pi)^{-n}S(\tau,z)z^{-\mu}z^{c_1(X)}
       \widehat\Gamma_X\Ch(v),\qquad
 \Ch_j(v)=(2\pi i)^j\ch_j(v).
\end{equation}
Here $z^{c_1(X)}$ acts by cup product with $\exp(c_1(X)\log z)$, using the real logarithm on $z>0$, and $\widehat\Gamma_X=\prod_\alpha\Gamma(1+\alpha)$ for the Chern roots of $TX$. The index $v$ is allowed to be in $K_0(X)\otimes\CC$, identified with cohomology by $\ch$ as justified in Section~\ref{sec:flags}. For a path with velocity operator $C_t=\dot\tau\star_\tau$, our equations and pairing are
\begin{equation}\label{connection}
 \begin{aligned}
 z\partial_t s&=-C_t s,\qquad
 z\partial_z s=(E\star_\tau/z-\mu)s,\\
 (s_v(\tau,e^{-\pi i}z),s_w(\tau,z))_X&=\chi(v,w).
 \end{aligned}
\end{equation}
Here $\chi$ denotes the bilinear Euler form. See \cite[Proposition 2.3.1, (3.4.5), Lemma 3.4.6 and \S4.5]{GGI}.

A semisimple point is called tame when the eigenvalues $u_j$ of $E\star_\tau$ are distinct. At a semisimple point, choose normalized idempotents $\Psi_j$ and a phase $\phi$ such that the projections $\im(e^{-i\phi}u_j)$ of distinct values are distinct. The canonical columns have $e^{u_j/z}s_j\to\Psi_j$ in a sector $|\arg z-\phi|<\pi/2+\epsilon$. We call their indices in \eqref{frame} their framed classes. In decreasing projection order these classes form a semiorthonormal basis, meaning that the Euler matrix is upper triangular with diagonal one. Columns with the same eigenvalue are mutually orthogonal. We use the holomorphic dependence at semisimple coalescence and the mutation rule on varying phases from \cite[Propositions 2.5.1 and 2.6.4, Remark 2.6.5 and \S\S4.3--4.5]{GGI}. In particular a labeled column keeps its framed class under a deformation along which its Laplace contour crosses no other critical value.

\section{The exterior flags}\label{sec:flags}

\subsection{The small algebra and the pencil}

We work in the orthonormal frame $v_i=\lambda\varepsilon_i$. Under \eqref{hyp}, put
\begin{equation}\label{phase}
 \lambda=\begin{cases}1& n\text{ even},\\ i& n\text{ odd},\end{cases}
 \qquad
 c=\langle v_1,\ldots,v_m\rangle_{0,m,n}
 =\begin{cases}1/2& n\text{ even},\\ -i/2& n\text{ odd},\end{cases}
 \qquad a=2\sqrt{2c}.
\end{equation}
Take $\arg a=0$ or $-\pi/4$, respectively. By \cite[Theorems 1.1 and 2.3, (15) and Corollary 5.4]{Hu}, the product converges near zero and
$\langle v_i,v_i,v_j,v_j\rangle_{0,4,1}=1$ even when $i=j$. The action of $W(D_m)$ by even signed permutations preserves the calibrated theory by deformation invariance, including the descendant invariants defining $S$.

At $\tau=0$ the quantum powers of $H$ through $r-1$ are ordinary powers. The small product formulas \cite[(18)--(21)]{Hu} give
\[
 H^{\star r}=H^r+4,\qquad H^{\star(r+1)}=H^{r+1}+12H,\qquad
 H^{\star(r+2)}=16H^{\star 2},\qquad H\star v_i=0 .
\]
The zero factor has identity $e_0$ and socle generator $p_0$ given by
\begin{equation}\label{small}
 e_0=1-H^{\star r}/16=3/4-H^r/16,\qquad
 p_0=-4H\star e_0=H^{r+1}/4-H .
\end{equation}
Both are null and $(e_0,p_0)_X=1$. We have $v_i\star v_j=\delta_{ij}p_0$ by the pairing and Weyl invariance. The $r$ nonzero eigenvalues of $E\star_0$, called exterior values below, are $T e^{-2\pi i j/r}$, where $T=r16^{1/r}$.

The defining pencil has $m$ distinct singular members. Indeed a kernel of dimension at least two would contain a projective zero of the other form, singular on the base locus. For corank one the derivative of the determinant is a nonzero multiple of evaluation of the other form on the kernel vector, again nonzero by smoothness. By Kuznetsov \cite[Theorem 5.5 and Corollary 5.7]{K}, since $m$ is odd, twisting the pencil decomposition by $\OO(k-1)$ gives
\begin{equation}\label{sod}
 \Db(X)=\langle\mathcal B,\OO(k),\ldots,\OO(k+r-1)\rangle,\qquad
 \mathcal B\simeq\Db(\mathcal C).
\end{equation}
Here $\mathcal C$ is $\PP^1$ with an order-two root at each discriminant point. The root stack decomposition \cite[Theorems 4.7 and 4.9]{BLS} and the exceptional pair on $\PP^1$ \cite{Bei} give a full collection of length $m+2$ on $\mathcal C$. We describe it in Section~\ref{sec:realize}. Hence $K_0(X)$ is free of rank $r+m+2=4n+4$ with unimodular Euler form. By Hirzebruch--Riemann--Roch the Chern character is injective after complexification and thus an isomorphism by the Betti numbers.

\subsection{Growth and line bundles}

Choose a sufficiently small negative $\theta$, put $\phi=\theta-\pi/2$ and order by decreasing $\re(e^{-i\theta}u_j)=\im(e^{-i\phi}u_j)$. Take representatives $1-k\le j\le r-k$ for the exterior labels. Those with positive projection are $1-k,\ldots,k-1$ and those with negative projection are $k,\ldots,r-k$. Small nonzero $\theta$ separates all exterior projections, including from zero. In Section~\ref{sec:realize} we specify how small it must be for a fixed perturbation.

\begin{proposition}\label{flags}
At nearby semisimple points where the phase is admissible, the spans of the initial segments of positive exterior columns equal the spans of the corresponding $\OO(j)$ in projection order. The analogous statement holds for terminal segments of negative exterior columns. The columns between them span
\begin{equation}\label{spaceB}
 \mathsf B=K_0(\mathcal B)\otimes\CC
   =\{y:\chi(\OO(j),y)=0,\quad k\le j\le k+r-1\}.
\end{equation}
The exterior columns are realized up to sign by mutations and Serre rotations of the lines in \eqref{sod}, leaving the residual category in place between the two groups.
\end{proposition}

\begin{proof}
By Property O and Gamma Conjecture I \cite[Corollary 7.7 and Proposition 7.8]{SS}, the Laplace representation in \cite[Proposition 3.4.8]{GGI} applies to $s_{\OO}$ at the small point. On fixed rays of argument in $(-\pi/2,\pi/2)$ it bounds the norm by a power of $|z|^{-1}$ times $|e^{-T/z}|$. Indeed the Laplace integrand after removing this exponential is regular at the initial point, with at most polynomial growth at infinity by regular singularity. Index rotation gives
\[
 s_{\OO(j)}(0,z)=e^{2\pi i j\mu/r}s_{\OO}(0,e^{2\pi i j/r}z)
\]
by the degree constraint and $c_1=rH$ \cite[Proposition 6.3 and Lemma 6.8]{SS}. Use ray $\theta$ for the positive group and $\theta-\pi$ for the negative group. In each case the rotated arguments lie in $(-\pi/2,\pi/2)$. By \eqref{connection}, transport along a short straight segment costs at most $\exp(C\|\tau\|/|z|)$. Choose the neighbourhood so that this exponent's numerator and all projection changes are less than a quarter of the minimum exterior gap, counting zero once.

The rays just chosen are interior to the sector of the canonical columns. On ray $\theta$ the positive estimate places each line class in the initial span ending at its label. Indeed the limiting normalized idempotents are independent, so a coefficient of any later column would violate the exponential bound. For a negative label $j$, pair $s_{\OO(j)}$ on the opposite ray against each strictly earlier column on ray $\theta$. The product decays exponentially, so the pairing $\chi(\OO(j),-)$ vanishes on every such column. Upper triangularity puts $\OO(j)$ in the terminal span starting at its label. Independence of the lines gives equality of the successive spans.

Move the last $2k-1$ lines in \eqref{sod} to the front by Serre rotation. The Serre functor is tensoring by $\OO(-r)$ followed by the even shift $[2n]$. Fullness and semiorthogonality are preserved by Serre duality. The two exterior groups now occur in increasing integer order within each group. On the left, select labels in projection order, moving each selected object left past the unselected ones by $(A,B')\mapsto(B',R_{B'}A)$. The unselected classes retain their original values modulo the selected span. On the right, work from the last label backwards using $(A,B')\mapsto(L_A B',A)$. These operations give the stated flags by the mutation formulas \cite[\S4.4]{GGI}. A semiorthonormal basis on each such flag is unique up to signs, by successive triangular elimination. The middle span is characterized by vanishing of the pairings with the negative group on the left and the positive group on the right. Serre duality turns the latter conditions into the remaining equations in \eqref{spaceB}. This also proves that the middle span is independent of the nearby point.
\end{proof}

\section{Splitting the zero cluster}\label{sec:split}
\subsection{A rescaled algebra}

Set $\tau=t\sum a_i v_i$ for nonzero complex $a_i$. The calculations are locally uniform in $(a_i)\in(\mathbb C^*)^m$. Let $Q(t)$ be the projection onto the whole zero cluster for Euler multiplication. It is holomorphic, self-adjoint and multiplication by $e=Q1$. Put
\[
 X_i=Qv_i-ta_i e,\quad V_i=X_i/t,\quad R=Qp_0/t^2 .
\]
Use the basis $(e,V_i,R)$ on the punctured disc, with metric $t^2(\ ,\ )$ and trace $t^2(e,-)$. 
\begin{lemma}\label{scaled}
The algebra and metric extend to zero in this basis and are holomorphic in $t^r$.
\end{lemma}

\begin{proof}
Under $t\mapsto\omega t$, $\omega^r=1$, the map $D|_{H^{2j}}=\omega^{-2j}$ identifies the products by the dimension axiom, since the output degree of an order-$l$ product term differs from the sum of input degrees by $(n-1)l$ modulo $r$ and $-2(n-1)\equiv1\pmod r$. Since $E(t)=rH+(1-n)t\sum_i a_i v_i$, we have $E(\omega t)=\omega^2 D E(t)$. The Euler multiplication changes by a common scalar and conjugation, so $Q(\omega t)=DQ(t)D^{-1}$. Thus $e,V_i,R$ transform by $D$ and the scaled metric is invariant. In the unscaled basis $(e,X_i,Qp_0)$ the weights are $0,1,2$. A coefficient from weights $i,j$ to weight $h$ has Taylor degrees congruent to $i+j-h\bmod r$. To avoid a pole it must vanish through order $i+j-h-1$. For $r\ge5$ the congruence gives this directly. For $r=3$ it does so except for a possible constant at difference three or linear term at difference four. The constants vanish by the small algebra and the linear term in the scalar component of $Qp_0\star Qp_0$ vanishes by Weyl invariance. For the metric the only possible poles are in the $V_i,R$ and $R,R$ entries. Their constant numerators vanish at zero and the latter has no linear term. The limiting $e,R$ pairing is one, the $e,e$ and $e,V_i$ entries vanish, and the $V_i,V_j$ block is the identity.

\end{proof}

\begin{lemma}\label{limit}
The limiting algebra has $m$ simple factors and a two-dimensional factor isomorphic to the dual numbers.
\end{lemma}
\begin{proof}
In the limiting algebra the triple trace of $V_i,V_j,V_k$ is zero unless all indices agree, when it is $-2a_i$. Indeed the fourth tensor gives $\delta_{ij}a_k+\delta_{ik}a_j+\delta_{jk}a_i-2\delta_{ij}\delta_{ik}a_i$, and the shifts subtract the first three terms. Projection off the exterior changes the unscaled primitive triple only by $O(t^3)$ since each exterior primitive evaluation is $O(t)$. Hence $V_iV_j$ for $i\ne j$ is a scalar multiple of $e$. Associativity on three distinct indices makes all these scalars zero. The elements $V_i^2+2a_iV_i$ differ only by multiples of $e$ by their pairings with $e,V_j$. Multiplication by a third $V_k$ makes the differences vanish. Denote the common value by $P_0$. Thus
\[
 V_iV_j=0\ (i\ne j),\quad V_i^2=P_0-2a_iV_i,
 \quad P_0V_i=P_0^2=0,\quad \operatorname{tr}P_0=1.
\]
Indeed $P_0 V_i=0$ follows by using the expression for $P_0$ with an index other than $i$, and then $P_0^2=0$. The elements $V_i^2/(4a_i^2)$ are mutually orthogonal idempotents spanning one-dimensional ideals. The remaining two-dimensional ideal contains the nonzero square-zero element $P_0$, hence is the dual-number algebra. On simple factor $i$, $V_i=-2a_i$ and the other $V_j$ vanish. On the central factor $V_i=P_0/(2a_i)$.

\end{proof}

\subsection{The central discriminant}

Lift these factors analytically in $t^r$ by idempotent lifting using a separating linear combination. Let $e_c$ be the central identity and choose a holomorphic lift $P_*$ of $P_0$ supported there, centered by subtracting half the ordinary multiplication trace on that factor times $e_c$. One can average over the stabilizer of $(a_i)$. Cayley--Hamilton on the rank-two factor gives $P_*^2=D_* e_c$. Put $P=t^2P_*$, so $P$ extends in the original coordinates with $P(0)=p_0$. 
\begin{proposition}\label{split}
The square of the centered generator satisfies
\[
 D_*=8c t^r\prod_i a_i+O(t^{2r}).
\]
\end{proposition}
\begin{proof}
Take the scaled triple trace of three distinct $V_i,V_j,V_k$. Its term of order $t^r$ is $c\prod_{b\notin\{i,j,k\}}a_b$. In fact this is the order-$(r+1)$ term of the unscaled triple of $X$'s divided by $t$. The dimension constraint gives degree $n$ at this order. The even sign changes force each remaining label to occur once, and the $(m-3)!$ orders cancel the Taylor factorial. The coefficient is therefore given by \eqref{phase}. In the full algebra the shifts use only the unit and constant metric. In each discarded exterior factor the evaluation of $v_i$ transforms by the $i$-th sign and the trace weight is sign invariant, since the exterior idempotent is uniquely labeled at zero. The shifted triple with its weight thus transforms by the product of the three signs. At even degree $r+1=m-3$ such a monomial must be the product of the complementary coordinates. Each shifted evaluation has a factor of its own coordinate through degree $m-2$ by the same parity argument. Hence the discarded triple has no such term.

The $m$ simple factors contribute $O(t^{2r})$ to the scaled triple because at least two evaluations vanish at zero. In the central factor $V_i=O(t^r)e_c+((2a_i)^{-1}+O(t^r))P_*$. Its triple contributes $D_* /(8a_i a_j a_k)+O(t^{2r})$ since the trace of $P_*$ tends to one. Comparing coefficients gives the formula since $8c=a^2$.
\end{proof}

\subsection{Two scales for the canonical coordinates}

By \cite[\S2.4]{GGI}, the derivative of a canonical coordinate is evaluation of the parameter velocity on the corresponding factor. Here the projected velocity is
$t\sum_i a_i(V_i+a_i e)$. On the central pair the two evaluations of $P_*$ are $\pm\sqrt{D_*}$. Hence the difference of the two velocity evaluations is
$m a t^{1+r/2}\sqrt{\prod_i a_i}(1+O(t^r))$. Integration from zero gives
\begin{equation}\label{values}
 \begin{aligned}
 u_i&=t^2\bigl(\tfrac12\textstyle\sum_j a_j^2-a_i^2\bigr)+O(t^{r+2}),\\
 u_\pm&=g(t)\pm a t^{m/2}\sqrt{\textstyle\prod_i a_i}(1+O(t^r)),\\
 g(t)&=\tfrac12 t^2\textstyle\sum_j a_j^2+O(t^{r+2}).
 \end{aligned}
\end{equation}
Square roots are chosen locally, starting positive for $\sqrt{\prod_i a_i}$ when the $a_i$ are positive. In particular $g$ is the average of the two central values and is holomorphic. For the simple factors, labeling can be continued using the limiting $V_i$ even where some $u_i$ coincide.

On the equal path $a_i=1$, $t>0$ small, the product is semisimple, with the $m$ values $u_i$ equal by permutation symmetry. The central pair precedes these $m$ values in projection order, with $u_+$ first since $\re(e^{-i\theta}a)>0$. Write $y\in\mathsf B$ for the framed class of this first central column. It is fixed along the path by flatness and is permutation invariant because its idempotent is fixed and normalization multiplies by a scalar.

We shall need its decay on the positive real ray. Bend the individual Laplace half-line from $u_+$ in \cite[Lemma 2.5.4 and (2.5.6)]{GGI} from angle $\theta-\pi/2$ to $\theta'-\pi/2$ for a small $\theta'>0$. No difference involving $u_+$ crosses this wedge. Indeed the exterior projections stay separated from the cluster and the other gaps have positive leading projected terms of orders $t^2$ and $t^{m/2}$ by \eqref{values}. Thus this contour deformation leaves the column unchanged even if projections of exterior values cross one another. The new sector contains $z>0$ in its interior. At each fixed small $t>0$ we have
\begin{equation}\label{decay}
 e^{g(t)/z}s_y(t,z)=O_t\bigl(\exp(-\re(u_+-g)/z)\bigr)\qquad(z\downarrow0).
\end{equation}

\section{Mellin initial data}\label{sec:mellin}
\subsection{The ambient character}

In this section $y$ may be any class in $\mathsf B$. Set $Z=(1,s_y(0,z))_X$ and write $\ch(y)=F(H)+\sum_i c_i\varepsilon_i$, where $F(H)$ is ambient and the primitive coordinates refer to the real frame. There is a unique expression such that, modulo $w^{2n+1}$,
\[
 4\cos^2(\pi w) F(-2\pi i w)=Q_y(w)=A_0 E_w^{k-1}+A_1 E_w^k,
 \qquad E_w=e^{-2\pi i w}.
\]
Indeed with $x=e^{-H}=1-T'$ and $\mathcal Q(x)=A_0 x^{k-1}+A_1 x^k$, we have $F(-H)=x\mathcal Q(x)/(1+x)^2$. Hirzebruch--Riemann--Roch gives for an ambient character $G(H)$
\[
 \chi(G)=[(T')^{2n}]\frac{(1+x)^2}{x}G(H).
\]
Indeed the Koszul resolution supplies $(1-e^{-2H})^2$ in the projective space residue, with denominator $(1-e^{-H})^{2n+3}$. Substitution of $T'=1-e^{-H}$ gives the formula. The rows $\chi(y,\mathcal O(j-r))$ reduce to extraction from $x^{r-j}\mathcal Q(x)$, a polynomial of degree at most $2n-1$ for all the required $j$. These rows are equivalent by Serre duality to those in \eqref{spaceB}. The two monomials in $\mathcal Q$ are independent to the required jet order and the ambient part of $\mathsf B$ is two-dimensional by \eqref{spaceB}. This proves the assertion.

\subsection{A scalar Mellin integral}

We use Givental's mirror theorem \cite[Theorem 0.1 and the following remarks]{Giv} and the calibrated $J$-function identity \cite[Proposition 2.3.1, Definition 3.6.3 and (3.6.7)]{GGI}. The index $r>1$ excludes a degree-one mirror correction. They give
\[
 Z=z^{-n}\sum_{d\ge0}\operatorname{Res}_{w=d}
 \frac{\pi^{n+1} Q_y(w)}{2^n\sin^{2n+1}(\pi w)}
 \frac{\Gamma(1+2w)^2}{\Gamma(1+w)^m}z^{-rw}\,dw .
\]
To check the sign, the degree-$d$ factor of $S(0,z)^T1=S(0,-z)^{-1}1$ is
\[
 \frac{\prod_{j=1}^{2d}(2H-jz)^2}{\prod_{j=1}^d(H-jz)^m}.
\]
Combining the grading with integration replaces $H/z$ in this factor by $H$ and contributes $4z^{-n-rd}$ to coefficient extraction in degree $2n$. The remaining factor from the framing is
$z^{rH}\Gamma(1+H)^m F(2\pi iH)/\Gamma(1+2H)^2$, apart from $(2\pi)^{-n}$. The primitive part pairs to zero. Express the finite products by Gamma quotients and set $w=d-H$. Reflection gives the factor $(\pi H/\sin\pi H)^{2n+1}\cos^2(\pi H)$. The sign $(-1)^d$ from the denominator is absorbed by $\sin(\pi(d-H))$ together with the residue orientation. This yields the displayed residue formula.

The sum is minus the upward vertical integral divided by $2\pi i$ on $-1/2<\re w<0$. Close to the right on positive half-integer lines. Duplication reduces the Gamma quotient up to an exponential and constant to $\Gamma(w+1/2)^2/\Gamma(w+1)^{2n+1}$. For $\sigma=\re w>1$ the inverse Gamma power $r$ is bounded by $C e^{r\sigma+r\pi|\im w|/2}|w|^{-r\sigma-r/2}$ by Stirling's formula \cite[\S5.11]{DLMF}. Indeed the factor $\Gamma(w+1/2)^2/\Gamma(1+w)^2$ is $O(|w|^{-1})$, while the duplication exponential $16^w$ has modulus $16^\sigma$. The net vertical decay margin in units of $\pi$ is $2n+1-2k-r/2>0$. This also allows any fixed number of logarithmic derivatives for positive $z$. Shift left to $-3/4$, crossing only a possible pole of order at most two at $-1/2$. At $-1/2$ the coefficient of $(w+1/2)^{-2}$ in the integrand with $Q_y(w)z^{-rw}$ removed is $-1/(2^{n+2}\sqrt\pi)$. The logarithmic derivative of its regularized factor is $r\gamma+2m\log 2$, where $\gamma$ is Euler's constant. With $q_0=Q_y(-1/2)$ and $q_1=Q'_y(-1/2)$ we obtain
\begin{equation}\label{mellin}
 \sqrt z Z=\frac{q_0(-r\log z+r\gamma+2m\log2)+q_1}
 {2^{n+2}\sqrt\pi}+O(z^{r/4}).
\end{equation}
\subsection{Data for the zero cluster}

The primitive coefficients in the $v_i$ frame of $s_y(0,z)$ are $i^n c_i/\lambda$, for the following reason. Weyl equivariance preserves the primitive subspace. There $c_1\cup$, $c_1\star_0$ and $\mu$ all vanish. The $z$-equation in \eqref{connection} forces the small calibration on this subspace to be constant, and its normalization at infinity makes it the identity.

Write
\[
 Q(0)s_y(0,z)=\sqrt z\, A e_0+\sum_i B_i v_i+z^{-1/2} C p_0,\qquad K=A+C.
\]
Then
\[
 C=\sqrt z Z+O(z^r|\log z|),\qquad
 K=\kappa+O(z^{r/4}),\qquad \kappa=\frac{q_0}{2^n\sqrt\pi}.
\]
Indeed $z\partial_z(H^j,s)=r(H\star H^j,s)/z+(j-n)(H^j,s)$ gives the remaining ambient components recursively. In particular $(H^r,s)=-4Z+O(z^{r-1/2}|\log z|)$, so $(e_0,s)=Z+O(z^{r-1/2}|\log z|)$. Also $(\mu e_0,s)=-(2n+1)Z/4+O(z^{r-1/2}|\log z|)$, whence $z\partial_z C=-rK/4+O(z^r|\log z|)$. These recurrences give polynomial upper bounds on the sections at zero. The linear map $y\mapsto(q_0,q_1,c_i)$ is invertible. The leading triangular transformation to $(K,C,B_i)$ has inverse of norm $O(1+|\log z|)$ and its perturbation is $O(z^{r/4})$. Thus for $\|y\|=1$ in $\mathsf B$ there are uniform bounds
\begin{equation}\label{poly}
 c_0\sqrt z/(1+|\log z|)\le\|s_y(0,z)\|\le C_0 z^{-N_0}\qquad(0<z\ll1)
\end{equation}
for some positive $c_0,C_0,N_0$.
\section{Uniform projection away from the exterior modes}\label{sec:graph}

A fixed-parameter asymptotic expansion does not give the bound needed when the parameter and $z$ tend to zero together. We obtain it from the equation in the $z$ direction.

\begin{lemma}\label{graph}
On the equal path there are constants $t_0,C_1>0$ such that, uniformly in $0\le t\le t_0$, $0<z\ll1$ and $y\in\mathsf B$, the section $s=s_y(t,z)$ satisfies
\[
 \|(1-Q(t))s\|\le C_1z\|Q(t)s\|.
\]
Consequently these sections form a graph of norm $O(z)$ over the entire zero cluster.
\end{lemma}

\begin{proof}
Normalize $\|y\|=1$ and write $w=1/z$. The equation is $s_w=(-E\star+\mu/w)s$. At fixed $t$ use block coordinates independent of $w$, diagonal on the exterior block, where the real parts of the generator's constant eigenvalues have absolute value at least $4b_0>0$. This is possible since $r$ is odd. By a fixed rescaling of the nilpotent at $t=0$ and then continuity, the cluster generator's constant part has norm less than $b_0/2$. These coordinates and their inverses are uniformly bounded for small $t$.

On $[w_0/2,2w_0]$ multiply the norm by $\exp(-b_0|w-w_0|)$ and denote the weighted supremum by $M$. By \eqref{poly} and the bounds $e^{Ct_0w}$ for transport and inverse transport, the weighted endpoint norms divided by $M$ are bounded by a polynomial in $w_0$ times
$\exp(-(b_0/2-3Ct_0)w_0)$. Indeed $M$ dominates the norm at $w_0$. Take $3Ct_0<b_0/2$.

Use variation of constants from the left endpoint for stable exterior modes and from the right endpoint for unstable ones. After weighting, their kernels are bounded by $e^{-3b_0|w-v|}$, so the exterior weighted norm is $O(M/w_0)$, including the endpoint terms. For the cluster integrate from $w_0$ in both directions. Its weighted kernel is bounded by $e^{-b_0|w-v|/2}$, giving an upper bound $C\|Q(t)s(w_0)\|+O(M/w_0)$. In each case the forcing term is the bounded matrix $\mu$ in these coordinates times $s(v)/v$. Absorption proves the desired estimate at $w_0$. The projection on the space of sections in question is injective, and the dimensions on both sides are $m+2$.
\end{proof}

\section{The scaled differential equations}\label{sec:system}

Return to the permutation-invariant first central class $y$ from Section~\ref{sec:split}. On the equal path put $\mathcal X=\sum_i X_i$. By symmetry the projected section is of the form
\[
 e^{g/z}Q s_y=\sqrt z A e+B\mathcal X+z^{-1/2}C P,\qquad
 K=A+C,\qquad x=t/\sqrt z,\quad \rho=a t^{m/2}/z .
\]
At $t=0$ the scalar $B$ equals every $B_i$ in Section~\ref{sec:mellin}. Use a prime for $d/dx$ at fixed $z$.

\begin{lemma}\label{moving}
The system has the form
\begin{equation}\label{system}
 \begin{split}
 A'&=m B-\frac{m\rho^2}{2x}C+E_A,\\
 C'&=-mB+E_C,\qquad B'=2xB-K+E_B .
 \end{split}
\end{equation}
For $N=|A|+|C|$ the errors satisfy the following uniform bounds for small $z,t$.
\begin{equation}\label{errors}
\begin{split}
 |E_A|&\lesssim (t^r+t^{r+2}/z+z)|B|+
 (\sqrt z+t^{r+1}/\sqrt z)N+
 t^r|\rho|^2 |C|/x,\\
 |E_C|&\lesssim(t^r+z)|B|+(\sqrt z+t^{r+1}/\sqrt z)N,\\
 |E_B|&\lesssim (\sqrt z+t^{r+1}/\sqrt z)|B|+
 (t+z+t^{r+2}/z)N .
\end{split}
\end{equation}
For use at large $\rho$ we specify that the $t^{r+2}/z$ term in $E_B$ multiplies $|C|$ only, and the $t^{r+1}/\sqrt z$ term in $E_C$ multiplies $|C|$ only.

\end{lemma}

\begin{proof}
Let $s=s_y$, $w=e^{g/z}Qs$ and $\partial_t Q$ denote the derivative of the projector. Since $Q$ commutes with multiplication and $Q(\partial_t Q)Q=0$,
\[
 Q\partial_t w=-z^{-1}(C_t-\partial_t g)w+
  e^{g/z}Q(\partial_t Q)(1-Q)s,
\]
so by Lemma~\ref{graph} the last term is $O(z)\|w\|$. In the unscaled frame $(e,\mathcal X,P)$ the centered velocity acts by multiplication by $\mathcal X+O(t^{r+1})e$ from \eqref{values}. Section~\ref{sec:split} gives
\[
 \begin{split}
 \mathcal X^2&=(-2t+O(t^{r+1}))\mathcal X+(m+O(t^r))P+O(t^{r+2})e,\\
 e_c&=O(1)e+O(t^{-1})\mathcal X+O(t^{-2})P,\\
 \mathcal X P&=O(t^{r+1})P+(m/(2t)+O(t^{r-1}))a^2t^m(1+O(t^r))e_c .
 \end{split}
\]
For the third line use the central restriction of $\mathcal X$ and $P^2=t^4D_*e_c$. The $e$ coefficient of $e_c$ is $1+O(t^r)$ since at the limit $e_c=e-\sum_i V_i^2/4=e+\sum_iV_i/2-mP_0/4$. The unscaled frame is regular and independent at zero. Its projected derivatives in $t$ are bounded. In particular $Q\partial_t e=Q(\partial_t Q)(1-Q)1=O(1)$. Its contributions to the $A,B,C$ rows are $O(\sqrt z|A|)$, $O(z|A|)$ and $O(z^{3/2}|A|)$, respectively. For $\mathcal X$ the derivative at zero projects to $-me_0$ by differentiating $Q^2=Q$. Its $e$ coefficient is $-m+O(t^r)$ by grading. For $P$ the derivative has $\mathcal X$ coefficient $1+O(t)$ because $(P,X_i)=O(t^{r+1})$ and $(p_0,\partial_t X_i)=-1$ at zero. Its $e$ coefficient is $O(t^{r+1})$ by pairing the derivative with $P$, since $(P,P)=O(t^{r+2})$, $(P,\mathcal X)=O(t^{r+1})$ and $(P,e)=1+O(t^r)$. In detail $(P,P)=t^2 D_*\operatorname{tr}_{\rm scaled}(e_c)$ and $(P,X_i)=t\operatorname{tr}_{\rm scaled}(P_* V_i)$. The latter trace is $O(t^r)$ by central restriction. The limiting simple idempotents $V_i^2/4$ have scaled trace $1/4$, so the central trace tends to $-m/4$. In particular $(P,P)=-7t^5+O(t^8)$ for $n=2$. 
For clarity, in the $x$ equation the three coefficient rows for $A,B,C$ multiply the original $t$ derivative by $1,\sqrt z,z$, respectively. In the $A$ row the leading term from $\mathcal X P$ is $-ma^2 t^{m-1}C/(2z^{3/2})=-m\rho^2 C/(2x)$. In the $B$ row the $-C$ term comes from the derivative of $P$, and the $-A$ term comes from $\mathcal X e$. In the $C$ row the pure multiplication error of size $t^{r+1}/\sqrt z$ can only arise from the $P$ column, since $\mathcal X e=\mathcal X$. Likewise the $t^{r+2}/z$ error in the $B$ row uses the $P$ column. Substitution gives \eqref{system}--\eqref{errors}, with quotients at $x=0$ interpreted by continuity.
\end{proof}
\section{Matching the two scales}\label{sec:matching}

\begin{proposition}\label{matching}
For the first central column we have
\begin{equation}\label{match}
 B(0)=\kappa\sqrt\pi/2,\qquad q_1=-4q_0\log(a/2).
\end{equation}
\end{proposition}

All limits in this section are along $z\downarrow0$. We impose decay at a fixed small $t_0$. For each sufficiently large fixed $R$ we then let $z$ tend to zero on the interval $|\rho|\le R$. Only after this limit will we use arbitrarily large $R$.

\subsection{A terminal inequality}

Use a dot for $x\,d/dx$. Put $q=|\rho|$ and $\omega=a/|a|$. In the region $q\ge R$ set
\[
 U=C+mB/(2x),\quad J=K/\rho,\quad V=xB/\rho,\quad
 L=|U|+|J|+|V|.
\]
For every sufficiently large fixed $R$, after taking $t_0$ and then $z$ small, equations \eqref{system}--\eqref{errors} give
\[
 \dot U=-m\rho J/2+O(\varepsilon q L),\quad
 \dot J=-m\rho U/2+O(\varepsilon q L),\quad
 \dot V=x^2(2V-J+O(\varepsilon L)).
\]
Here $\varepsilon$ can be made arbitrarily small by increasing $R$ and decreasing $t_0,z$. To check uniformity use $q/x^2=|a|t^{r/2}$, $t^{r+2}/z=q t^{r/2}/|a|$, and $1/x=o(1)$ uniformly. In $\dot U$ the $m xB$ terms cancel. In $\dot J$ one divides the errors in $xK'$ by $\rho$, and in the fast equation one divides $E_B$ by $\rho$. More explicitly $|C|\lesssim L$, $|B|\le qL/x$ and $|A|\lesssim qL$. With $\eta=t^{r/2}+t+z+x^{-2}+q^{-1}$, the two refinements after \eqref{errors} give
\[
 x|E_C|/q+|E_B|/q+x|E_A|/q^2\lesssim\eta L .
\]
Thus no further power of $q$ is lost in these substitutions.

Consider the real function
\[
 D=\re(U\overline J)-(q/x^2)|V|^2 .
\]
Its derivative in $\log x$, divided by $q$, is
\[
 -\tfrac m2\re(\omega)(|U|^2+|J|^2)-4|V|^2+2\re(\overline V J)
 +O(\varepsilon L^2).
\]
This is negative definite when $\varepsilon$ is small, since $m\ge7$ and $\re\omega\ge 1/\sqrt2$. At $t=t_0$ the exponential bound \eqref{decay} makes $D$ exponentially small, allowing powers of $z^{-1}$. Thus at the point $x=X_R$ where $q=R$,
\begin{equation}\label{terminal}
 \re(U\overline J)\ge |B|^2/R-O(e^{-c_0/z}).
\end{equation}
Here $c_0>0$ can depend on the fixed endpoint. We used $(q/x^2)|V|^2=|B|^2/q$. In particular $|B(X_R)|\le C_R(|K(X_R)|+|C(X_R)|)+o(1)$.

\subsection{Reduction on the inner interval}

Write $X_R=(R/|a|)^{2/m}z^{-r/(2m)}$ and $M=1+\sup_{[0,X_R]}(|K|+|B|+|C|)$. All constants may now depend on $R$. Directly from \eqref{errors}, for some fixed $\nu>0$ (for example $1/m$),
\[
 \int_0^{X_R}(|E_A|+|E_C|)\,dx+\sup |E_B|\le O_R(z^\nu M),
 \qquad \sup |K'|\le O_R(z^\nu M).
\]
For example $t^{r+2}/z=O_R(z^{r/m})$ and $\sup|\rho|^2/x=R^2/X_R$. Solving the $B$ equation backwards and using \eqref{terminal} gives
\[
 \sup |B|\le C_R(1+\sup(|C|+|K|))+O_R(z^\nu M).
\]
For the rest of this section put $F(x)=e^{x^2}\int_x^\infty e^{-s^2}\,ds$. The bound follows from the exact backward formula
\[
 B(x)=e^{x^2-X_R^2}B(X_R)+\int_x^{X_R} e^{x^2-v^2}(K(v)-E_B(v))\,dv.
\]
In $L^1[0,X_R]$, and also pointwise at zero,
\[
 B=F K+O_R(z^{\nu/2}M).
\]
Indeed the terminal term is a multiple of $e^{x^2-X_R^2}$ with integral $O(1/X_R)$. The forcing error integrates with the kernel $F=O(1/(1+x))$ and replacing $K(s)$ by $K(x)$ costs at most $\sup|K'|$ times a kernel of first moment $O((1+x)^{-2})$. Extending the constant term to infinity costs another terminal term.

Consequently, with uniform additive errors $O_R(z^{\nu/2}M)$,
\begin{equation}\label{volterra}
 K(x)=K(0)-\frac m2\int_0^x \rho(s)^2 C(s)\frac{ds}{s},
 \qquad C(x)=C(0)-m\int_0^x F(s)K(s)\,ds.
\end{equation}
Substitute the first equation into the second. The absolute value of the integral kernel is bounded by $C_m |\rho(s)|^2\log(X_R/s)/s$ since $F(v)\le 1/(2v)$. Its integral is bounded independently of $z$ because $|\rho(s)|^2=R^2(s/X_R)^m$. Gronwall's inequality and the bound for $\sup|B|$ now give
\[
 M\le C_R(1+|\log z|)+O_R(z^{\nu/2}(1+|\log z|)M).
\]
Thus $M=O_R(1+|\log z|)$ and all the accumulated errors tend to zero even after multiplication by any fixed power of $|\log z|$. Since $B(0)$ is independent of $z$, $F(0)=\sqrt\pi/2$ and $K(0)\to\kappa$, this proves the first equation of \eqref{match}.

\subsection{The logarithmic constant}

For the kernel $F$ one has
\[
 \int_0^x F(s)\,ds
 =\tfrac12(\log x+\gamma/2+\log2)+O(x^{-1}).
\]
Indeed $F(x)=\frac12\int_0^\infty e^{-xv-v^2/4}\,dv$. Integrate in $x$ and subtract $e^{-v}$ from $e^{-v^2/4}$ in the resulting logarithmic integral. The subtracted term gives $\log(1+x)$ inside the factor $1/2$. The remaining constant is
$\lim_{p\to0}(2^{p-1}\Gamma(p/2)-\Gamma(p))=\log 2+\gamma/2$.
The remaining Laplace tail is $O(1/x)$ since the difference vanishes at $v=0$.

Let $d_*=(q_1+4q_0\log(a/2))/(2^{n+2}\sqrt\pi)$. In \eqref{volterra}, the part $C(0)-mK(0)\int_0^x F$ for $x=(\rho/a)^{2/m}z^{-r/(2m)}$ tends to
\[
 c_*(\rho)=\kappa(-\log(\rho/2)-\gamma)+d_* .
\]
This uses both the $\log z$ and constant terms of Section~\ref{sec:mellin}. On the ray $\rho=\omega q$, $0<q\le R$, this free term is bounded by $C_R(1+|\log \rho|)$ even for $x<1$, by splitting at $x=1$.

After substitution in \eqref{volterra}, the kernel in the $\rho$ variable is bounded in absolute value by $|\sigma|\log(R/|\sigma|)$ along the segment from zero to $\rho$, $|\rho|\le R$, and tends to $\sigma\log(\rho/\sigma)$, because $2xF(x)\to1$. More precisely, writing $x_\sigma=(\sigma/a)^{2/m} z^{-r/(2m)}$, the kernel is
\[
 m\sigma\int_{x_\sigma}^{x_\rho}F(v)\,dv .
\]
The estimate follows from $F(v)\le1/(2v)$. Dominated convergence in the Volterra series gives at every fixed $\rho=\omega q$ with $q>0$
\[
 C\longrightarrow C_*(\rho)=c_*(\rho)+
 \int_0^\rho \sigma\log(\rho/\sigma) C_*(\sigma)\,d\sigma,
 \qquad K\longrightarrow-\rho C_*'(\rho).
\]
For clarity the first application of the majorant kernel to $1+|\log\sigma|$ is uniformly bounded, and subsequent iterates are bounded by a constant times the powers of its total mass divided by factorials. The differentiated limit for $K$ follows directly from its integral equation.

To finish the proof of Proposition~\ref{matching}, differentiate the limiting equation for $\rho\ne0$. We obtain $\rho^2 C_*''+\rho C_*'-\rho^2 C_*=0$, and the integral term is $O(|\rho|^2(1+|\log \rho|))$ at zero. The unique solution is $C_*=\kappa K_0(\rho)+d_* I_0(\rho)$ by the expansion at zero \cite[(10.31.2)]{DLMF}, with the principal logarithm on our ray. Taking the limit of \eqref{terminal} gives $\re(C_*(\omega R)\overline{-C_*'(\omega R)})\ge0$ for every sufficiently large fixed $R$. Here $B(X_R)/X_R\to0$. Since $\re\omega>0$, the growing term has $I_0'(\omega R)/I_0(\omega R)\to1$ and $K_0$ and its derivative decay \cite[(10.40.1)--(10.40.4)]{DLMF}. Thus any nonzero $d_*$ violates this inequality. This proves \eqref{match}.
\section{The integral central class}\label{sec:integral}

\begin{proposition}\label{integral}
Set
\[
 \ell=\log(2c)/(\pi i),\quad b=k-1-\ell,\quad
 \sigma=(-1)^{\lfloor n/2\rfloor}.
\]
Thus $\ell=0$ or $-1/2$ for even or odd $n$. Up to sign the framed class $y$ is integral, has Euler norm one, and satisfies
\[
 \operatorname{ch}(y)= F(H)+\frac{\sigma}{2}\sum_{i=1}^m\varepsilon_i,\qquad
 F(-H)=2^n(-1)^{k-1}\frac{x^k(1+b+b x)}{(1+x)^2},\quad x=e^{-H}.
\]
\end{proposition}
\begin{proof}
Equation \eqref{match} and Section~\ref{sec:mellin} determine the class up to scale. If $q_0=0$, both ambient coefficients and all primitive coordinates vanish, which is impossible. First normalize to $q_0=2^n$. Then $q_1/(-2\pi i q_0)=\ell$ and $\lambda i^{-n}=\sigma$. In fact $q_0=(-1)^{k-1}(A_0-A_1)$ and $q_1/(-2\pi i)=(-1)^{k-1}((k-1)A_0-kA_1)$, giving the two coefficients displayed above. For odd $n$, $\log(a/2)=-\pi i/4$ fixes the sign of $\ell$. In dimension four $F(H)=\operatorname{sech}^2(H/2)$ and $\ch(y)=1-[\Pi]+H^4/24$. This is the plane ideal class by Grothendieck--Riemann--Roch, since $c(N_{\Pi/X})=(1+H)^4/(1+2H)^2$ on $\Pi$.

Hereafter use $T'=1-x$ as in Section~\ref{sec:mellin}. The primitive Euler form is the positive dot product in the real coordinates since dualization cancels the sign of \eqref{mark} and $H$ kills the primitive classes. Therefore
\[
 \chi(y,y)=4^n[(T')^{2n}]\left(\frac{x}{(1+x)^2}+b+b^2\right)+m/4
 =-r/4+m/4=1 .
\]
This proves that the chosen normalization differs from the asymptotic one by at most a sign.

For integrality, test against the following coherent $K$-classes. Write $U=1-[\mathcal O_X(-1)]$.

\begin{itemize}
\item $U^j$ for $0\le j<n$,
\item differences of maximal plane sheaf classes realizing a root basis of $D_m$,
\item $U^j[\OO_\Pi]$ for $0\le j\le n$.
\end{itemize}

For the second group the difference has pure primitive character, by the normal bundle sequence and primitive annihilation by $H$. The planes have all the even sign choices of the marked half-sum by the coordinate involutions of \cite[Notation 7.3 and Lemmas 7.5--7.6]{Hu}. Indeed, writing $v=[\Pi]-H^n/4$ and $g_i$ for the $i$th coordinate involution in a diagonal pencil, we have $\varepsilon_i=v+g_i v$. Thus $g_i$ fixes $\varepsilon_i$, and for $j\ne i$, $g_i\varepsilon_j=\varepsilon_i+g_j\varepsilon_i-\varepsilon_j$. Pairing with $\varepsilon_i$ in the positive metric gives $g_j\varepsilon_i=-\varepsilon_i$. Products of two involutions realize every pairwise sign change. Differences of the resulting half-sums include $\varepsilon_i\pm\varepsilon_j$ for $i\ne j$. The list is unimodular for the Euler pairing. Indeed in the codimension filtration the complementary degrees pair by $\int H^j[\Pi]H^{n-j}=1$ up to sign, while in the middle the determinant has absolute value $4\cdot(1/4)=1$, by projecting the plane orthogonally off $D_m$. These classes span the full even cohomology. Integral Euler tests therefore suffice for membership in the coherent lattice.

For $\chi(y,\mathcal O_X(j))$ the coefficient formula of Section~\ref{sec:mellin} gives an integer immediately, since the denominator $(1+x)^2$ cancels and $2^n b$ is integral. The root tests are integral since the root coordinates have even sum. For a plane twist, projection to $\Pi$ in Riemann--Roch gives ambient contribution $[(T')^n]x^{-j-1}F(-H)$. The primitive contribution is $m\sigma/4$. Thus
\[
 4\chi(y,\mathcal O_\Pi(j))
 =(-1)^{k-1}\sum_{p=0}^n 2^p(n+1-p+2b)
 [(T')^p](1-T')^{k-j-1}+m\sigma .
\]
Here the coefficient sum follows by expanding $(1+x)^{-2}=(2-T')^{-2}$, with the chosen plane from \eqref{mark}. The term $p=1$ vanishes modulo four since $n+2b$ is even. The remaining residue $(-1)^{k-1}(n+1+2b)+m\sigma$ is zero modulo four in both parities. This completes the integrality proof. The decomposition \eqref{sod} splits $K_0(X)$ integrally. Since $y\in\mathsf B$, the class is integral in the residual summand as well.
\end{proof}
\section{The remaining columns and the exceptional collection}\label{sec:realize}

\subsection{Recovering the primitive projections}

\begin{lemma}\label{Y}
Up to a common sign, the $m$ framed classes $Y_i$ at the coalescing value have primitive Chern characters $\varepsilon_i$.
\end{lemma}
\begin{proof}
The action of permutations on the $m$ simple factors on the equal path is the ordinary permutation action by \eqref{values} and the labeling in Lemma~\ref{limit}. Normalize the $m$ idempotents by the same choice of square root of their common squared length. Equivariance and uniqueness give the same permutation action on their canonical columns $Y_i$. They are mutually Euler orthonormal. Their primitive coordinates have the form $\alpha \varepsilon_i+\beta\sum \varepsilon_j$, and their ambient parts coincide. The norm of $Y_1-Y_2$ shows $\alpha^2=1$ because the primitive Euler pairing is the dot product.

To determine $\beta$, fix distinct positive numbers $b_1<\cdots<b_m$ close to one. Choose $\theta<0$ sufficiently small that $b_2^2<b_3^2\cos\theta$, and then fix sufficiently small $t>0$. First take $a_i(h)=1+h(b_i-1)$ for $0\le h\le1$. By holomorphy and permutation equivariance, $u_i-u_j$ is divisible by $a_i-a_j$ with
\[
 u_i-u_j=-t^2(a_i-a_j)(a_i+a_j+O(t^r)).
\]
The estimate is uniform up to $h=0$ by the holomorphic expansion in \eqref{values}. The coalescing labels therefore split without further crossings. Apply \cite[Proposition 2.5.1 and Lemma 2.5.4]{GGI} near the initial point and continue by the strict gaps for $h>0$.

Next rotate $a_1,a_2$ together through an angle $\pi$, leaving the others fixed at $b_j$. The common translation of the cluster does not affect projection order. Throughout the rotation, the last $m-2$ values are strictly later in projection than the central pair and both moving values, by \eqref{values}. Indeed the largest possible projected subtraction for a moving value is $t^2 b_2^2+O(t^{r+2})$, strictly smaller than $t^2 b_3^2\cos\theta+O(t^{r+2})$. They keep their mutual order. The scaled simple factors are individually labeled on this path, and the central pair remains split since the product of the $a_i$ never vanishes. All simple values are distinct since the $|a_i|$ are distinct, and exterior gaps persist. For $j\ge3$ the half-line $u_j+e^{i\phi}\RR_{>0}$ avoids every other value. By \cite[Proposition 3.6]{QH}, applied to each of these columns along the tame path, their framed classes remain fixed even when other columns undergo mutations.

The endpoints are related by the even sign change on the first two primitive directions. Equivariance shows that it fixes the lines of $Y_3,\ldots,Y_m$. For $Y_3$ the components outside the first two positions cannot all vanish because $\alpha\ne0$. So the sign change fixes the vector, giving $\beta=0$. This argument uses only separation of the $m-2$ stationary labels. It places no condition on the braid executed by the other four.
\end{proof}

\subsection{Coordinates of the residual category}

Let $\pi:\mathcal C\to\PP^1$ be the root stack in \eqref{sod}, with reduced root divisors $D_i$. On the stack use the classes $e_i$ of the shifted nontrivial point simples, $a_0$ of the structure sheaf, and $\delta$ of an ordinary point. The standard full collection has classes $(e_i,a_0,a_0+\delta)$ by the root stack decomposition \cite[Theorems 4.7 and 4.9]{BLS} and \cite{Bei}. Its Gram matrix is
\[
 \begin{pmatrix} I_m&\boldsymbol1&\boldsymbol1\\0&1&2\\0&0&1\end{pmatrix}.
\]
Indeed $0\to\mathcal O\to\mathcal O(D_i)\to S_i\to0$ gives the nontrivial simple $S_i$, with $\chi(S_i,\OO)=-1$ and $e_i=-[S_i]$. If $T_i$ is the trivial simple, the two successive inclusions $\OO\subset\OO(D_i)\subset\OO(2D_i)$ give $[S_i]+[T_i]=\delta$ since $\OO(2D_i)=\pi^*\OO_{\PP^1}(1)$.

In coordinates $x=\sum n_i e_i+u a_0+t'\delta$, define $c_i=n_i+u/2$ and $s=\sum n_i-2t'$. Then
\[
 \chi(x,x')=c\cdot c'-ruu'/4+(s u'-u s')/2 .
\]
The skew kernel $s=u=0$ is exactly the primitive space, since the latter is Euler orthogonal to ambient cohomology and has dimension $m$. Its integral lattice in these coordinates is $D_m$ (integer vectors of even sum). Section~\ref{sec:integral} exhibits the geometric primitive lattice as the same $D_m$ by unimodularity. Indeed an integral class with purely primitive character expands in the filtered basis with all lower coefficients zero and with zero plane coefficient. The higher coefficients vanish as well. The two orthonormal coordinate frames differ by a signed permutation, since the shortest nonzero vectors of $D_m^*$ are exactly the signed coordinate vectors. Thus the $c$ coordinates are the ordinary primitive projection up to a signed permutation.

\subsection{Realization by exceptional objects}
\begin{proof}[Proof of Theorem~\ref{main}]

By the norm formula each $Y_i$ has $u=0$ and its $c$ is a signed coordinate vector. The first central class $y$ has $c$ coordinates of absolute value $1/2$, so $u(y)=\pm1$. Choose its sign to have $u=1$. From $\chi(Y_i,y)=0$ we obtain $s(Y_i)=\pm1$. Adjust signs and reorder the orthogonal labels so $s(Y_i)=1$. Then $Y_i=e_i$ or $-e_i-\delta$. Write $I$ for the second set. From the same orthogonality $y=a_0-\sum_{i\notin I}e_i+h\delta$ for an integer $h$ by Proposition~\ref{integral}. The second central column is, up to sign, $y+\delta$. Indeed the common right kernel of the $Y_i$ rows is spanned by $y,\delta$, and triangularity against $y$ and norm one give this formula. Indeed $\chi(y,\delta)=1$ and $\chi(\delta,y)=-1$. Thus after sign choices the Euler matrix on the residual columns in their asymptotic order is
\begin{equation}\label{resmatrix}
 \begin{pmatrix}
 1&2&-\boldsymbol1^{\mathsf T}\\
 0&1&-\boldsymbol1^{\mathsf T}\\
 0&0&I_m
 \end{pmatrix}.
\end{equation}

To realize these classes, move the last $m$ columns to the front numerically by right-mutating the central pair through them. Both central classes have pairing $-1$ against each $Y_i$ on the right, so the resulting pair is $y+\sum Y_i$ and its translate by $\delta$. With the above signs this first class has $u=1$ and is in the left annihilator of the $Y_i$. It equals $a_0-\sum_{i\in I}e_i+(h-|I|)\delta$. More explicitly start with the standard collection of point objects followed by $a_0,a_0+\delta$. Tensor by $\mathcal O(\sum_{i\in I}D_i)$ and a coarse twist. Specifically use
\[
 \OO\Bigl(\sum_{i\in I}D_i\Bigr)\otimes\pi^*\OO_{\PP^1}(h-|I|).
\]
For $i\in I$ the tensor operation interchanges the two point simples, sending $e_i$ to $-[T_i]=-e_i-\delta$. It fixes $e_i$ for $i\notin I$. The first line class becomes exactly $y+\sum_iY_i$ by the divisor sequences, and the second is its translate by $\delta$. Apply the inverse mutations to move this pair to the front. They lift the stated operations on classes by \cite[\S4.4 and Remark 4.6.3]{GGI}, with shifts allowed for signs. Insert the resulting full collection between the two exterior groups of Proposition~\ref{flags}. All its framed classes now agree with the canonical columns. By \eqref{frame} this is the required Gamma Conjecture II identification.
\end{proof}

\paragraph{AI disclosure.}
OpenAI's ChatGPT was used to develop the argument, draft the manuscript and perform automated checks of the proof and references. No human verification is claimed.

\end{document}